\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Finite Recognition by Coherent Amitsur Cubes}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Finite Recognition by Coherent Amitsur Cubes},
  pdfkeywords={Amitsur cube, homotopy coherence, augmentation ideal, graded relations, derived algebra}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\theoremstyle{plain}
\newtheorem*{mainA}{Theorem A}
\newtheorem*{mainB}{Theorem B}
\newtheorem*{mainC}{Theorem C}
\newcommand{\Cat}{\mathcal C}
\newcommand{\Dia}{\mathcal D}
\newcommand{\Pos}{\mathcal P}
\newcommand{\UU}{\mathcal U}
\newcommand{\RR}{\mathcal R}
\newcommand{\J}{\mathfrak j}
\newcommand{\m}{\mathfrak m}
\newcommand{\dd}{\partial}
\newcommand{\der}{\mathbb L}

\newcommand{\tens}{\otimes^{\der}}
\newcommand{\cop}{\amalg^{\mathrm h}}
\newcommand{\gr}{\mathrm{gr}}
\newcommand{\ho}{\mathrm{Ho}}

\newcommand{\A}{\mathbb A}

\newcommand{\HF}{\widetilde H}
\newcommand{\sa}[1]{\Sym_K(#1)}

\DeclareMathOperator{\Map}{Map}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\fib}{fib}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator*{\holim}{holim}
\DeclareMathOperator*{\hocolim}{hocolim}
\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
\title{Finite Recognition by Coherent Amitsur Cubes}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
For an augmented commutative differential graded algebra over a
field of characteristic zero, consider the labelled derived tensor
products of the base field, with all comparisons and their
higher homotopies. We prove that the punctured cube on $r\ge2$
labels classifies finite positive minimal algebras exactly up to
isomorphism modulo the $r$th power of the augmentation ideal.
The converse uses a functorial model for the limits of test diagrams.
Its augmentation ideal has vanishing $r$th power.
If one keeps only the diagram in the homotopy category, the
invariant stabilizes at three labels and records exactly the
quadratic quotient. For two-stage algebras we express the full
classification by orbits of truncated relation ideals, allowing
mixed word lengths. A nonzero list of relations of common length $d$ first
differs from the zero list at $d+1$ labels. We give sharp bounds for the
recognition of maps and realize the homogeneous classification
by polynomial observations on a common affine space.
\end{abstract}



\section{How many labels detect a relation?}

Fix a field $K$ of characteristic zero. Consider the two
augmented commutative differential graded algebras
\[
 A_d=(K[x]\otimes\Lambda(y),\ \dd y=x^d),\qquad
 A_0=(K[x]\otimes\Lambda(y),\ \dd y=0),
 \qquad |x|=2,\quad |y|=2d+1 ,
\]
where $d\ge2$ is fixed and $\dd x=0$. Their homology differs
in degree $2d$. Yet the two derived self-intersections
$K\tens_{A_d}K$ and $K\tens_{A_0}K$ are equivalent.
Taking any larger number of copies of $K$ still gives
equivalent individual algebras. What changes if we keep
the comparisons between all these tensor products?

For a positive integer $r$, write $[r]=\{1,\ldots,r\}$
and let $\Pos_r$ be its poset of nonempty subsets.
For an augmented algebra $A\to K$ define
\begin{equation}\label{eq:cube}
 \UU_r(A)(S)=\mathop{\bigotimes\nolimits^{\der}_{A}}\limits_{s\in S} K,
 \qquad
 \RR_r(A)=\holim_{S\in\Pos_r}\UU_r(A)(S).
\end{equation}
The tensor factors are labelled by $S$ and taken over $A$.
An inclusion inserts units. We regard $\UU_r(A)$ as a
homotopy-coherent diagram, retaining the homotopies for
composition and all their compatibilities. An equivalence
means an equivalence in the functor $\infty$-category with this
fixed index poset. Adding $A$ at the empty set gives a cone and
a comparison $\eta_A:A\to\RR_r(A)$. The integer $r$ counts
labels. The largest tensor product in the diagram uses $r$ copies
of $K$.

For the example above the first distinguishing value is
$r=d+1$. For $d\ge3$ even the diagrams obtained by taking
homotopy classes of all the structure maps are isomorphic
for every $r$. We will see exactly where this loss of
information occurs.

\subsection{Main results}

We use homological grading, with differential of degree $-1$.
All free commutative algebras are graded commutative, with
the Koszul sign rule. Write $\m_A$ for the augmentation ideal
of a strict model. A \emph{finite positive semifree} algebra
is free as a graded algebra on finitely many positive-degree
generators, ordered so that each differential uses earlier
generators. It is \emph{minimal} if the differentials belong
to $\m_A^2$. We count factors with multiplicity in the word
length of a monomial.

\begin{mainA}[Classification by a finite quotient]
Let $A$ and $C$ be finite positive minimal algebras and $r\ge2$.
Then
\begin{equation}\label{eq:jet}
 \UU_r(A)\simeq\UU_r(C)
 \quad\Longleftrightarrow\quad
 A/\m_A^r\cong C/\m_C^r ,
\end{equation}
where the right side means a strict isomorphism of augmented
DG algebras.
\end{mainA}

Thus the diagram remembers the differential through word
length $r-1$, up to a change of generators. This is a classification of objects. The unmodified
limit $\RR_r(A)$ can be much larger than this quotient.
If we retain only the diagram in the ordinary homotopy category,
Theorem~\ref{th:ordinary} shows that for all $r\ge3$ the
classification reduces to the quotient modulo $\m^3$.

We make the isomorphism criterion explicit for
two-stage algebras. Fix finite positive graded vector spaces
$V$ and $Y=\langle y_1,\ldots,y_a\rangle$. Set
\begin{equation}\label{eq:two}
 P=\sa V,\quad \J=P_{>0},\qquad
 Q_F=(P\otimes_K\sa Y,\ \dd V=0,\ \dd y_i=F_i\in\J^2).
\end{equation}
Each $F_i$ has homological degree $|y_i|-1$ or is zero.
Write $P_r=P/\J^r$ and $L_r(F)=(F_1,\ldots,F_a)P_r$.
A \emph{marked} equivalence is taken under $\UU_r(P)$ using
the displayed inclusions. It fixes the given closed generators
coherently. It imposes no marking on $Y$.

\begin{mainB}[Relation ideals for two-stage algebras]
For the fixed graded spaces in \eqref{eq:two} and $r\ge2$,
the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\UU_r(Q_F)$ and $\UU_r(Q_G)$ are equivalent.
\item $Q_F/\m_{Q_F}^r$ and $Q_G/\m_{Q_G}^r$ are isomorphic
as augmented differential graded algebras.
\item An element of $\Aut_{\gr}(P_r)$ takes $L_r(F)$ to $L_r(G)$.
\end{enumerate}
A marked equivalence exists precisely when $L_r(F)=L_r(G)$.
For $r=1$ all these cubes are constant at $K$.
\end{mainB}

The automorphisms in (iii) preserve homological degrees and
may have nonlinear terms. When $V$ lies in degree $c$ and
$Y$ in degree $dc+1$, the answer for $r>d$ reduces to the
$\GL(V)$-orbit of the span of the $F_i$ in $\Sym^d_K(V)$.
For $r\le d$ the entire list is invisible. This includes
exterior powers when $c$ is odd.

\begin{mainC}[Recognition of maps]
Suppose $A$ admits a finite positive semifree model with
generator degrees at most $N$. Let $C$ be connective and let
$I_C=\fib(C\to K)$ have zero homology below $c\ge1$.
If $rc>N$, the map of derived mapping spaces
\begin{equation}\label{eq:mapmain}
 \Map(A,C)\longrightarrow\Map(\UU_r(A),\UU_r(C))
\end{equation}
is bijective on components. At every basepoint it induces
isomorphisms on $\pi_i$ for $1\le i<rc-N$ and a surjection
for $i=rc-N$. At $rc=N$ it is still surjective on
components. These bounds are sharp for $r\ge2$ as the algebras vary.
\end{mainC}

Section~\ref{sec:maps} proves Theorem C by the tensor-power
error formula. Section~\ref{sec:trunc} proves Theorem A by
counting labels in short words in one direction and using
a nilpotent model for test diagrams in the other.
Sections~\ref{sec:class} and~\ref{sec:ordinary} prove Theorem B
and explain the effect of forgetting coherence.
Section~\ref{sec:geom} realizes the homogeneous classification
by actual polynomial observations, using the same affine source
and the same tests for all coefficient lists of a given size.

\subsection{Relation to earlier work}

The join used in Goodwillie's $T_{r-1}$ for the identity
\cite{Goodwillie} gives the indexing in \eqref{eq:cube}.
Eldred \cite{Eldred} develops the associated adjunction and
studies cocategory for spaces. The fiber calculation in
Section~\ref{sec:maps} belongs to cubical descent and the Adams
tower \cite{DR,Mathew}. We work with one finite diagram, before
the iteration used to form an excisive approximation.

There are two close precedents for the role of powers.
In rational Lusternik--Schnirelmann theory, F\'elix and
Halperin \cite{FH} relate category to the word-length
projection of a Sullivan model. In particular,
Lemaire \cite[Proposition~1.3]{Lemaire} recalls a splitting
of the rational type of a Ganea space involving the power
quotient and a wedge of spheres. This concerns a space
modeled by cohomologically graded algebras.
In the setting of structured ring spectra,
Harper and Hess \cite{HH} study homotopy completion,
Kuhn and Pereira \cite[Theorem~2.20 and Example~3.3]{KP}
identify operadic truncations with the Goodwillie tower
of the identity, and Blomquist \cite{Blomquist} studies
completion by iterated suspension. The calculation in
Lemma~\ref{lem:short} is the expected excision property of a
power quotient.

Here the object to classify is the entire labelled diagram
in connective DG algebras. For the reverse implication we
construct a nilpotent model for limits of \emph{arbitrary}
test diagrams with trivial singleton values. The construction
uses polynomial forms and the simplex contraction
\cite{CG,Lunardon}. When one forgets coherence, the appearance
of the quadratic differential is consistent with the classical
role of that differential in the homotopy Lie algebra of a
Sullivan model \cite{FHS}. In an associative setting,
Lu, Palmieri, Wu and Zhang \cite{LPWZ} recover relation
coefficients from higher products on Ext. Our two-stage
invariant uses an ideal and permits nonlinear graded changes of
closed generators. The geometric realization uses tensoring
by spaces as in higher Hochschild homology \cite{GTZ} and the
polynomial observation diagrams of \cite{Li}.

\section{The comparison map and its connectivity}\label{sec:maps}

Let $\Cat$ denote the $\infty$-category of augmented connective
commutative DG $K$-algebras, with quasi-isomorphisms inverted.
The zero object is $K$. We use the characteristic-zero model
by commutative DG algebras \cite{Hinich}. Semifree extensions
compute cell attachments. The derived tensor over a commutative
algebra computes a pushout, and its underlying module is the
derived module tensor product. This last description follows
also by using semifree resolutions. Shifts are homological,
so $K[n]$ lies in degree $n$. A connected augmentation means
that $H_0(A)\to K$ is an isomorphism.

\subsection{An adjunction for the entire diagram}

Let $\Dia_r\subseteq\operatorname{Fun}(\Pos_r,\Cat)$ be
the full subcategory of diagrams taking singletons to zero
objects. Colimits in $\Dia_r$ are computed pointwise, since
a colimit of zero objects is zero.

\begin{lemma}\label{lem:adj}
For $E\in\Dia_r$ there is a natural equivalence of spaces
\[
           \Map_{\Dia_r}(\UU_r(A),E)
           \simeq\Map_{\Cat}(A,\holim E).
\]
It takes a comparison $\alpha$ to $(\holim\alpha)\eta_A$.
In particular $\UU_r$ preserves colimits.
\end{lemma}
\begin{proof}
Right Kan extend $E$ to the full cube. Its value at the
empty set is $\holim E$. On the same full cube left Kan
extend the diagram on the empty set and singletons with
values $A$ and $K$, respectively. The restriction of this
left extension to nonempty sets is precisely $\UU_r(A)$.
The two Kan extension adjunctions reduce the calculation to
maps on the empty set and singletons. All choices at singletons,
including the homotopies for arrows into them, have contractible
spaces since the targets are terminal. Evaluation at the empty
set gives the formula and the stated description of the unit.
\end{proof}

\subsection{The tensor-power error}

\begin{proposition}\label{prop:error}
Let $C$ satisfy the target hypotheses of Theorem C.
There is a natural fiber sequence of underlying $C$-modules
\begin{equation}\label{eq:error}
 I_C^{\otimes_C^{\der}r}\xrightarrow{\ \mu_r\ } C
                \xrightarrow{\ \eta_C\ }\RR_r(C).
\end{equation}
The first map tensors the maps $I_C\to C$ and multiplies.
The comparison induces isomorphisms on homology below $rc$
and a surjection in degree $rc$. In particular
\[
 \tau_{\le rc-1}C\simeq\tau_{\le rc-1}\RR_r(C),\qquad
                 C\simeq\holim_r\RR_r(C)
\]
as augmented algebras, using restriction to the first labels
for the tower.
\end{proposition}
\begin{proof}
In the stable category of $C$-modules take the external tensor
cube of $r$ copies of $C\to K$ over $C$. Its vertices are the
underlying modules of the full cube. Taking fibers in the $r$
directions in succession computes the fiber from the initial
vertex to the punctured limit. Exactness of tensor products in
each variable gives the first term of \eqref{eq:error} with
the indicated map.

The tensor of modules starting in degrees $a$ and $b$ starts
in degree at least $a+b$ over a connective algebra, for instance
by the two-sided bar construction. Thus the fiber starts in
degree $rc$. The stable punctured limit is connective since
$rc\ge1$. This justifies computing the limit before imposing
connectivity. Forgetting algebra structure preserves limits
in the unbounded setting, and the augmentation adds no extra
term here because $\Pos_r$ has contractible nerve.

The long exact sequence proves the homology claims. The
comparison is an algebra map, giving the assertion on Postnikov
truncations. In each degree the tower of homology groups is
eventually constant with value the homology of $C$. The
derived inverse-limit exact sequence gives the last equivalence.
\end{proof}

\begin{lemma}\label{lem:product}
A product of $r$ positive-degree classes of $C$ maps to zero
in $H_*(\RR_r(C))$.
\end{lemma}
\begin{proof}
Represent the factors by module maps $C[n_i]\to I_C$.
Their tensor followed by $\mu_r$ represents the product,
so the claim follows from \eqref{eq:error}.
\end{proof}

\subsection{A sharp bound for maps}

\begin{proof}[Proof of Theorem C]
By Lemma~\ref{lem:adj} the map in \eqref{eq:mapmain} is
induced by $C\to\RR_r(C)$. The fiber $M$ of the map on
augmentation ideals is the fiber in \eqref{eq:error}, since
the augmentations have the same target. Put $t=rc$.

Fix a map from the given semifree model to $\RR_r(C)$.
Its space of lifts is computed one generator at a time.
For a generator of degree $n$ the attaching element is a cycle
of degree $n-1$ in the previous augmentation ideal. Mapping
the attachment amounts to specifying a nullhomotopy of that
cycle. Relative to a lift on the previous stage and the
prescribed nullhomotopy in the target, the obstruction to
extension is a class in $H_{n-1}(M)$. Once a lift exists the
space of extensions is, after choosing one, equivalent to
$\Map_{\mathrm{Mod}_K}(K[n],M)$. Indeed the cell is the
free augmented algebra attachment for the inclusion of the
sphere $K[n-1]$ in its contractible disk. The free algebra
adjunction changes the relative lifting problem into this
sphere-to-disk problem in complexes.

If $t\ge N$, the obstructions vanish since $n-1<t$,
so every component lifts. If $t>N$, the extension
space is connected and has $\pi_i=H_{n+i}(M)=0$ for
$1\le i<t-n$. Induction along the finite tower of lift spaces
now gives a nonempty connected fiber with vanishing $\pi_i$
for $1\le i<t-N$. The exact sequence of a homotopy fiber
gives precisely the asserted range.

For sharpness let $C$ be free on $r$ distinct generators
$z_1,\ldots,z_r$ of degree $c$ with zero differential.
The product $z_1\cdots z_r$ survives even for odd $c$.
For $A$ free on a closed generator of degree $N=rc$, the
maps taking it to zero and to this product differ on homology.
They yield homotopic cube maps by Lemmas~\ref{lem:adj}
and~\ref{lem:product}. More generally, for a free source on
one closed generator of degree $1\le N<rc$, the map on
$\pi_{rc-N}$ at zero identifies with the homology comparison
on augmentation ideals in degree $rc$. The same product belongs to its kernel.

For $r\ge2$ surjectivity can also fail one degree higher. With
$V=\Span_K\{z_1,\ldots,z_r\}$, the degree-$rc$ map on
homology induced by $\mu_r$ is the projection
$V^{\otimes r}\to\Sym_K^r(V)$. Indeed, the normalized bar
model has zero internal differential and positive bar length
starts in degree at least $rc+c+1$. Swapping two distinct
factors with the Koszul sign gives a nonzero kernel element
by subtraction. Exactness forbids surjectivity in degree
$rc+1$ of the homology comparison. For the free source this
is failure of surjectivity on $\pi_{rc-N+1}$ at zero.

Finally suppose $r\ge2$ and take the source to be $C$ with one
additional generator $y$ of degree $rc+1$, with
$\dd y=z_1\cdots z_r$. The map $\eta_C$ on the closed
generators extends to this source because the product dies
in $H_*(\RR_r(C))$. A lift to $C$, even up to homotopy, would
have to send each $z_i$ to its own homology class since
$c<rc$. Their product is nonzero in homology, whereas the
differential of the image of $y$ forces it to vanish. Thus surjectivity on components can fail
already at $N=rc+1$.
\end{proof}

\begin{corollary}\label{cor:ff}
On algebras satisfying both bounds in Theorem C, $\UU_r$
is fully faithful after passage to homotopy categories if
$rc>N$. In particular it reflects equivalences there.
\end{corollary}
\begin{proof}
Apply the bijection on components to every pair of objects.
An inverse lifts by fullness, and faithfulness verifies the two identities.
\end{proof}

The target here is $\ho(\Dia_r)$. Passing first to
$\ho(\Cat)$ and then forming a category of diagrams can lose
information even for arbitrarily large $r$, as we prove in
Section~\ref{sec:ordinary}.

\section{Classification by the truncated differential}
\label{sec:trunc}

Homological degree and word length can behave very differently.
We now use the number of distinct labels in a monomial to
recover a quotient by word length, with no upper bound on the
degrees of the generators.

\subsection{A derived quotient on a strict cube}

Write $T_s$ for the derived functor of
$D\mapsto D/\m_D^s$, $s\ge1$. For clarity, it can be
computed by taking a cofibrant replacement before forming the
ordinary quotient. Indeed, on cofibrant objects
$\m_D/\m_D^2$ computes derived indecomposables, by the
adjunction with the square-zero algebra $M\mapsto K\oplus M$.
For semifree algebras one has
\[
    \m_D^j/\m_D^{j+1}\cong
    \Sym_K^j(\m_D/\m_D^2)
\]
with the differential induced by the linear terms. This
identification also holds for retracts. Symmetric powers
preserve quasi-isomorphisms over $K$ by exactness of finite
group coinvariants in characteristic zero. The finite
filtration proves homotopy invariance of the quotient on
cofibrant objects. In particular the projections to $T_s$
and the transitions $T_s\to T_{s-1}$ are natural in the
derived category of algebras, with all coherences.

Let $A=(\sa X,\dd)$ be a finite positive minimal model.
Choose a semifree resolution
\[
             A\lhook\joinrel\longrightarrow D
               =A\otimes_K\sa W\xrightarrow{\sim} K
\]
of its augmentation. Such a resolution can be built by adjoining
generators of degree $n+1$ to kill positive homology in degree
$n$, successively for $n\ge1$. Each step preserves lower
homology and the union has homology $K$.
A strict full cube is given by
\begin{equation}\label{eq:strict}
 D(S)=A\otimes_K\Sym_K\Bigl(\bigoplus_{i\in S}W_i\Bigr)
 \qquad(S\subseteq[r]).
\end{equation}
Here $W_i$ is a copy of $W$ and uses the differential of
$D$ in its own label. The arrows are inclusions. These are
the ordinary coproducts of copies of the cofibration $A\to D$
over $A$, computing the required derived coproducts.
The initial vertex is $A$.

\begin{lemma}\label{lem:short}
If $1\le s\le r$, the natural map
\begin{equation}\label{eq:short}
        T_s(A)\longrightarrow
        \holim_{S\in\Pos_r} T_s(\UU_r(A)(S))
\end{equation}
is an equivalence.
\end{lemma}
\begin{proof}
Apply the ordinary quotient to \eqref{eq:strict} at every
vertex, which is allowed by cofibrancy. In underlying complexes
compute the total cofiber one direction at a time. Each inclusion
is injective on graded vector spaces. Its cofiber is computed
by the ordinary quotient, with basis the monomials that use
the new label. After taking any number of such quotients the
remaining arrows are still injective, since the surviving
monomials use every label already processed and inclusions
preserve these basis elements. The differential is the induced
quotient differential. We do not require it to preserve the
set of labels of each monomial.

At the end, surviving monomials must use every one of the $r$
labels and have length less than $s$. There are none. In a
stable category the total fiber is a shift of the total cofiber,
so the cube is cartesian. Its limit is connective, and the
underlying calculation gives \eqref{eq:short} in $\Cat$.
\end{proof}

\subsection{From a coherent equivalence to a strict isomorphism}

The pointwise quotient in Lemma~\ref{lem:short} is important.
For example, when $r=2$ the unmodified limit has underlying
augmentation ideal the loop of the augmentation ideal of
$K\tens_A K$. It can retain classes in arbitrarily high
degrees even when $A/\m_A^2$ is finite dimensional.
For $A=\Lambda(x)$ with $|x|=1$ and zero differential,
$K\tens_A K$ is polynomial on one generator of degree two.
Indeed adjoining $u$ with $\dd u=x$ resolves $K$ over $A$.

\begin{proof}[Proof of Theorem A, forward implication]
Let $\alpha:\UU_r(A)\simeq\UU_r(C)$. Applying $T_s$ pointwise
and taking limits in \eqref{eq:short} gives equivalences
$e_s:T_s(A)\simeq T_s(C)$ for $1\le s\le r$, compatible with
the transitions. In particular we have a homotopy-commutative square
\[
\begin{array}{ccc}
 A/\m_A^r &\xrightarrow{\ e_r\ }& C/\m_C^r\\
 \downarrow &&\downarrow\\
 A/\m_A^2 &\xrightarrow{\ e_2\ }& C/\m_C^2 .
\end{array}
\]
One must still obtain a strict algebra isomorphism. Write
$C=(\sa Z,\dd)$. Precompose $e_r$ with the quotient of $A$
and represent the composite by an augmented DG map
$f:A\to C/\m_C^r$ using cofibrancy of $A$.
The map $e_2$ can be taken to be the square-zero map induced
by an equivalence of complexes $\ell:X\to Z$.
Indeed, pointwise $T_2$ factors through derived indecomposables
followed by the square-zero functor. This right adjoint
preserves limits. Thus \eqref{eq:short} for $s=2$ is obtained
from the corresponding comparison on indecomposables, which
is an equivalence since the square-zero functor detects them.

By minimality the complexes $X$ and $Z$ have zero differential.
The square-zero adjunction identifies homotopy classes of
maps $A\to K\oplus Z$ with graded linear maps $X\to Z$.
The square therefore says that the linear term of $f$ is
the isomorphism $\ell$. Since $f$ kills $\m_A^r$, it descends
to a strict map of the quotients. On each graded piece of their
finite ideal filtrations it is $\Sym_K^j(\ell)$ for $0\le j<r$.
It is consequently bijective and is a DG isomorphism.
\end{proof}

\subsection{A nilpotent model for the limit}

For the converse we need to test maps \emph{out of} a cube.
The test diagram need not be an Amitsur cube. This extra
generality will allow a Yoneda argument.

\begin{lemma}\label{lem:nil}
For $E\in\Dia_r$, the homotopy limit of $E$ has a functorial
model $N(E)$ with $\m_{N(E)}^r=0$. More precisely, on strict
diagrams with singleton values $K$ there is a natural zigzag of
equivalences between this model and the derived limit.
\end{lemma}
\begin{proof}
Work first in unbounded
augmented commutative DG algebras, where fibrations are
surjections in all degrees. At the end we take the
connective cover, using cycles in degree zero.

\smallskip
\noindent\emph{Compatible forms.}
Let $\Delta^S$ have vertex set $S$, with polynomial forms
\[
 \Omega_S=K[t_i,dt_i:i\in S]\big/\bigl(\textstyle\sum t_i-1,
                        \textstyle\sum dt_i\bigr).
\]
Here $d_{\rm f}t_i=dt_i$, and a $p$-form has homological degree
$-p$. For $M_S=\m_{E(S)}$ let $W(E)=K\oplus J$, where
\[
 J=\left\{(\omega_S)\in\prod_S\Omega_S\otimes M_S:
 \ \omega_T|_{\Delta^S}=(1\otimes E(S\subseteq T))\omega_S
                     \ \text{for }S\subseteq T\right\}.
\]
We use the total differential, with the internal differential
multiplied by $(-1)^p$ on $p$-forms. This is a finite
Thom--Whitney construction \cite{CG}. We verify directly
that it computes the homotopy limit.

We compare on augmentation ideals, keeping a single scalar
copy of $K$ at every stage. First, $W$ preserves objectwise
quasi-isomorphisms, without a singleton condition. Add faces in increasing order of size.
When adding $S$, the previous data prescribe a boundary value
in $\Omega(\partial\Delta^S)\otimes M_S$, where boundary forms
are compatible families on the proper faces. Restriction from
$\Omega_S$ is surjective. Indeed, extend one face at a time.
For the face $t_i=0$, pull back the remaining discrepancy
by the projection with coordinates $t_j/(1-t_i)$ for $j\ne i$.
Multiply by $(1-t_i)^m$ with $m$ larger than all pole orders.
This preserves the value on the desired face. On previously
treated faces the correction vanishes by compatibility where
the projection is defined and hence polynomially everywhere.
For an interval the extra factor ensures vanishing at the
opposite endpoint. At a vertex there is no boundary condition.
Thus each step is a pullback of complexes along a surjection.
The short exact sequence for such a pullback proves the claim
by induction, since tensoring over $K$ preserves quasi-isomorphisms.

Second, if $E$ is inverse Reedy fibrant, the constants
$\lim E\to W(E)$ are a quasi-isomorphism. Now add faces in
\emph{decreasing} order of size. When adding $S$ let
$L_S=\lim_{T\supsetneq S}M_T$, with empty limit zero.
On ideals, the two constructions take pullbacks along
\[
             M_S\longrightarrow L_S,\qquad
  \Omega_S\otimes M_S\longrightarrow\Omega_S\otimes L_S .
\]
For the second pullback restrict the forms on all larger
faces to $\Delta^S$. Tensor products over $K$ commute with
these finite limits. The first arrow is a matching fibration,
hence degreewise surjective in the unbounded model, and so
is the second. Constant forms compare their sources and targets
by quasi-isomorphisms, by polynomial contraction of the
simplex to a vertex. The same short exact sequence proves the
claim. Applying both comparisons to a functorial inverse Reedy
fibrant replacement identifies $W(E)$ with the derived limit.

\smallskip
\noindent\emph{Removing zero-forms.}
Return to the original $E$ with singleton values $K$.
Write $J^{[p]}$ for the part of form degree $p$.
All elements of $J^{[0]}$ vanish at every vertex.
On one-forms use the operator
\[
              (h\omega)_S(x)=\sum_{i\in S} t_i(x)
                         \int_{[v_i,x]}\omega_S ,
\]
where $v_i$ is vertex $i$ and the segment is oriented towards $x$.
The integral means polynomial integration in the segment
parameter, available in characteristic zero. On a face,
terms from vertices outside the face have zero coefficient.
Thus $h$ preserves compatibility. It takes values in
$J^{[0]}$ since each integral contributing at a vertex has
identical endpoints. With this sign convention for the
simplex contraction \cite{Lunardon}, the fundamental theorem of
calculus gives
\[
    (h d_{\rm f} f)_S(x)=f_S(x)-\sum_{i\in S}t_i(x)f_S(v_i)
                       = f_S(x) \qquad(f\in J^{[0]}).
\]
It follows that $J^{[1]}=d_{\rm f}J^{[0]}\oplus\ker h$.
Define
\[
               N'=K\oplus\ker h\oplus\bigoplus_{p\ge2} J^{[p]} .
\]
This is a DG subalgebra. The internal differential preserves the
kernel, the form differential raises form degree, and products
of two ideal elements have form degree at least two.
\par The complementary subcomplex
$J^{[0]}\oplus d_{\rm f}J^{[0]}$ is contractible by $h$
on the second summand and zero on the first, since the internal
terms cancel with the totalization signs. Thus the inclusion
is a quasi-isomorphism. Every product of $r$ ideal
elements vanishes since $\dim\Delta^S\le r-1$. Taking the
connective cover preserves this property and computes the
connective limit, as connective cover is right adjoint to
inclusion. Thus $N(E)=\tau_{\ge0} N^{\prime}$.
\end{proof}

\begin{proof}[Proof of Theorem A, converse]
Write $[B,D]$ for homotopy classes of augmented maps.
For semifree $B$ and a strict target $N$ with $\m_N^r=0$,
maps $B\to N$ factor uniquely through $B/\m_B^r$.
So do homotopies, since a path object is the connective cover of
\[
                 K\oplus\bigl(K[t,dt]\otimes\m_N\bigr)
\]
with endpoint evaluations. Constants are a quasi-isomorphism
and evaluation at both endpoints is surjective in positive
degrees. Thus an isomorphism $\phi:A/\m_A^r\to C/\m_C^r$
induces a bijection $[C,N]\to[A,N]$, natural in such strict
targets. This uses cofibrancy of the \emph{sources} $A,C$.
It does not require the quotients to be cofibrant.

Apply this observation to Lemma~\ref{lem:nil}. The adjunction
of Lemma~\ref{lem:adj} gives natural bijections
\[
 [\UU_r(C),E]\ \cong\ [C,N(E)]
       \ \xrightarrow{\ \phi^*\ }\ [A,N(E)]\
       \cong\ [\UU_r(A),E].
\]
Here the outer brackets are taken in the homotopy category
of coherent diagrams. To spell out naturality, use the presentation
by strict diagrams localized at objectwise weak equivalences
for a combinatorial model category \cite[proof of Corollary~1.5.2]{HinichDK}.
A diagram with singleton values equivalent to $K$ admits
a natural objectwise equivalence from the diagram replacing
those values by $K$ and outgoing maps by units. The calculation
is natural for strict maps after this replacement. It thus
passes to derived arrows, since cofibrant and fibrant replacements
preserve the singleton condition up to equivalence. Yoneda now gives
$\UU_r(A)\simeq\UU_r(C)$.

We record the compatibility needed for markings. If strict maps
from a semifree $P$ to $A$ and $C$ induce a strictly commuting
triangle with $\phi$ on the quotients, the displayed bijections commute with
restriction to $\UU_r(P)$. Evaluate at $E=\UU_r(C)$ on the
identity. The resulting equivalence commutes with the given
maps from $\UU_r(P)$ up to homotopy. Choosing this homotopy
gives an equivalence under $\UU_r(P)$.
\end{proof}

Only the forward implication used minimality. The converse
uses a nilpotent model of each test limit, without identifying
that limit with the power quotient of any given algebra.

\begin{example}[A differential involving a nonclosed generator]
\label{ex:three}
Let $A_\lambda=K[t]\otimes\Lambda(a,b,v,y)$ with
\[
 |a|=|b|=1,\quad |t|=2,\quad |v|=3,\quad |y|=7,\qquad
 \dd v=ab,\quad \dd y=\lambda tav,
\]
and $\dd a=\dd b=\dd t=0$. This is minimal and
$\dd^2y=0$ since $a^2=0$. For $\lambda=0,1$ the quotients
modulo the third power are identical. Modulo the fourth
power, $tav$ is a nonzero cycle. It cannot be a boundary for
$\lambda=0$, since then every boundary is divisible by $ab$.
For $\lambda=1$ the degree-six cycles are unchanged and the
boundary space gains exactly this line. By Theorem A the
first distinguishing depth is four. This example uses the
converse when a differential depends on another generator
with nonzero differential.
\end{example}

\section{The relation ideal at finite depth}\label{sec:class}

Fix $V$ and $Y$ as in \eqref{eq:two}. The differential of a
generator may contain terms of several word lengths.
Throughout this section ideals are graded by homological degree.

\subsection{What the marked polynomial algebra records}

\begin{proposition}\label{prop:kernel}
The inclusion of $P$ followed by the comparison has kernel
on homology
\begin{equation}\label{eq:kernel}
 \ker\bigl(P\longrightarrow H_*(\RR_r(Q_F))\bigr)
                      =(F_1,\ldots,F_a)+\J^r .
\end{equation}
\end{proposition}
\begin{proof}
The relations are boundaries and $\J^r$ dies by
Lemma~\ref{lem:product}. For the reverse inclusion take the
limit of the pointwise quotient maps and use
Lemma~\ref{lem:short}. This gives a factorization in $\Cat$
\[
       Q_F\longrightarrow\RR_r(Q_F)
             \longrightarrow T_r(Q_F)
\]
of the ordinary quotient. Sending $Y$ to zero defines a
DG map $T_r(Q_F)\to P_r/L_r(F)$ with zero target differential.
On $P$ the resulting composite is the residue map. This proves
the other inclusion, with no word-homogeneity assumption.
\end{proof}

\begin{lemma}[Changing the high terms]\label{lem:change}
If $F_i-G_i\in\J^r$ for every $i$, then
$\UU_r(Q_F)\simeq\UU_r(Q_G)$ under $\UU_r(P)$.
\end{lemma}
\begin{proof}
The identity on generators defines a strict isomorphism of
the quotients modulo the $r$th powers, over $P_r$.
For $r\ge2$ apply the marked construction at the end of
the proof of Theorem A. The case $r=1$ is immediate.
\end{proof}

\subsection{Changing the generators of an ideal}

\begin{lemma}\label{lem:list}
If $r\ge2$ and $L_r(F)=L_r(G)$, then there is a degree-preserving
invertible change of the $y_i$ over $P$ taking the list $G$ to
a list $G'$ with $G'_i\equiv F_i\bmod\J^r$.
\end{lemma}
\begin{proof}
Set $S=P_r$, $\m=\J/\J^r$ and $L=L_r(F)$. The two lists
give surjections of free graded right modules
$W\otimes_K S\to L$, where $W$ has basis $w_i$ of
degrees $|y_i|-1$ mapping to the entries of the respective lists. After reduction to $L/L\m$, the
surjections from $W$ differ by a graded invertible linear
change, by splitting their kernels in each degree.
Make that constant change on $G$. The remaining differences
belong to $L\m$, so each is a sum of the new $G_j$ times
homogeneous right coefficients in $\m$. Lift those coefficients
to $\J$. The resulting correction matrix $B$ has entries
of positive degree wherever nonzero, so it sends a basis
element only to elements of strictly lower basis degree
times coefficients. Hence $B$ is nilpotent and $1+B$ is
invertible over $P$.

Use these same changes on the generators $y_i$.
For a coefficient $b\in P$, $\dd(y_j b)=G_j b$ in the
original model. Right coefficients thus give the required
differential without a sign change. The new free generators
give a DG isomorphism over $P$.
\end{proof}

\subsection{Removing the marking}

\begin{proof}[Proof of Theorem B]
For a marked comparison the map from $P$ in
\eqref{eq:kernel} is preserved, by naturality of $\eta$.
Thus the two ideals in $P_r$ are equal. Conversely,
Lemmas~\ref{lem:list} and~\ref{lem:change} give a marked
equivalence from this equality.

For the unmarked assertion, Theorem A gives
(i) $\Leftrightarrow$ (ii). Assume (ii) and write
\[
       S=\Sym_K(V\oplus Y)/(V\oplus Y)^r .
\]
Here $(V\oplus Y)^r$ denotes the $r$th power of the ideal
generated by the displayed space. The DG isomorphism gives
a graded algebra automorphism $\phi$ of $S$.
The ideal generated by the images of the differential on $S$
is exactly $L_r(F)S$ on the source and $L_r(G)S$ on the target,
by the derivation rule. Consequently
\begin{equation}\label{eq:bigideal}
                     \phi(L_r(F)S)=L_r(G)S .
\end{equation}

The automorphism need not preserve the given copy of $V$.
On indecomposables restrict its linear part to $V$, writing
this injection as $(a,b):V\to V\oplus Y$.
Choose a graded map $h:Y\to V$ such that $a+hb$ is invertible.
Indeed split $V=\ker a\oplus V'$ and
$V=\operatorname{im} a\oplus V''$. The map $b$ is injective on $\ker a$.
Send $b(\ker a)$ isomorphically onto $V''$ and extend $h$
with image in $V''$. Projection onto $\operatorname{im} a$ first detects
the $V'$ component, and then $hb$ detects the kernel component.

Let $\rho_h:S\to P_r$ fix $V$ and send $y$ to $h(y)$.
This is a graded retraction. It need not respect differentials.
The graded map $\psi=\rho_h\phi|_{P_r}$ has invertible
linear part, hence is an automorphism by the finite filtration.
Equation~\eqref{eq:bigideal} gives
$\psi(L_r(F))\subseteq L_r(G)$. Repeating the argument with
$\phi^{-1}$ gives the reverse dimension inequality. Since
$P_r$ is finite dimensional, the inclusion is equality. This
proves (iii) even when the generator degrees overlap.

Finally, any graded automorphism of $P_r$ lifts to a graded
automorphism of $P$. Lift the images of the generators
homogeneously. Their linear terms are invertible, and all
nonlinear terms use generators of smaller degree. Inverting
in increasing degree proves the claim. Apply this change to
$F$ and use the marked assertion to obtain (i).
\end{proof}

\begin{example}[Mixed word lengths]\label{ex:mixed}
Take $|x|=2$, $|z|=4$ and $|y|=7$.
The relations $xz$ and $xz+x^3$ agree modulo $\J^3$.
At depth four the marked cubes differ, since the degree-six
parts of the two truncated ideals are distinct lines.
The unmarked cubes agree at every depth by the change
$z\mapsto z+x^2$. Restricting to linear changes would
give a wrong answer here.
\end{example}

\begin{corollary}[First distinguishing depth]\label{cor:hom}
Suppose $V$ is concentrated in degree $c\ge1$ and $Y$ in
degree $dc+1$ for $d\ge2$. Put
$U_F=\Span_K\{F_i\}\subseteq\Sym^d_K(V)$.
For $r\le d$ all lists give equivalent marked cubes.
For $r\ge d+1$ the unmarked cubes agree exactly when $U_F$
and $U_G$ are in the same $\GL(V)$-orbit. A marked equivalence
exists exactly when the two subspaces are equal.
In particular the first depth distinguishing any nonzero
list from zero is $d+1$.
\end{corollary}
\begin{proof}
All relations vanish in $P_r$ for $r\le d$. Otherwise the
degree-$dc$ piece of $L_r(F)$ is exactly $U_F$ and generates
the ideal. A graded change on $V$ can only be linear here.
Apply Theorem B.
\end{proof}

For odd $c$ a nonzero list requires $\dim V\ge d$, since
$\Sym^d_K(V)$ is then an exterior power.
The threshold in Corollary~\ref{cor:hom} concerns objects.
For example, if $c=1$ and $N=d+1$, at $r=d+1$ the uniform
injectivity bound of Theorem C still fails at equality.

\section{What the ordinary homotopy category forgets}
\label{sec:ordinary}

\subsection{Stabilization at three labels}

Write $\overline{\UU}_r(A)$ for the diagram in $\ho(\Cat)$
obtained by taking the homotopy class of each arrow. We always
retain the labels. The following comparison explains exactly
which terms of a minimal differential can still be detected.

\begin{theorem}\label{th:ordinary}
Let $A,C$ be finite positive minimal algebras. For every $r\ge3$,
\[
 \overline{\UU}_r(A)\cong\overline{\UU}_r(C)
       \quad\Longleftrightarrow\quad
 A/\m_A^3\cong C/\m_C^3
\]
where the right side is a DG isomorphism. When these conditions
hold, the ordinary diagrams can be identified simultaneously
for all finite nonempty sets and injections.
\end{theorem}

\begin{proof}
First consider three labels. The three pairs and the triple
form a category with just three nonidentity arrows, all pointing to
the triple. Extending from this subcategory by left Kan extension
adds the singleton values $K$, since $K$ is initial.
An isomorphism in the ordinary diagram category on the
subcategory lifts to a coherent equivalence. Choose representatives
for its four components and a homotopy for each of the three
squares. There are no composable nonidentity arrows requiring
additional choices. Thus ordinary isomorphism on three labels
is equivalent to coherent equivalence there. Restriction and
Theorem A prove necessity.

To see why more labels add no ordinary information, let
$T\in\Cat$ and set $G_A(T)=\pi_1\Map(A,T)$ at the zero map.
Write $U_S(A)$ for the vertex indexed by $S$.
There are natural identifications of pointed sets
\begin{equation}\label{eq:orbits}
       [U_S(A),T]\cong G_A(T)^S/G_A(T)
\end{equation}
for simultaneous right translation. We concatenate paths in the
order of traversal. Indeed, mapping the
coproduct of the copies of $K$ under $A$ into $T$ gives
a point of $\Map(A,T)$ and, for each label, a path from zero
to that point. Transport the endpoint back to zero.
Two choices of transport differ by a common loop on the right.
Conversely such translation just changes the transport.
Equivalently, fixing one of the paths identifies the components
with $|S|-1$ independent loop classes. Injections act on
\eqref{eq:orbits} by restriction of tuples.

Suppose the quotients agree. By Theorem A there is an
isomorphism of the ordinary diagrams on three labels.
On mapping into $T$, it induces natural pointed bijections
$f_{ij}:G_C(T)\to G_A(T)$ on the three pairs, using the
coordinate $g_i g_j^{-1}$. On a triple represented by
$(g,h,1)$ the coordinates satisfy
\[
          f_{12}(gh^{-1})=f_{13}(g)f_{23}(h)^{-1}.
\]
Taking $h=1$ and then $g=h$ shows that the three bijections
coincide. Their common value is a group isomorphism by the
same equation. Applying it coordinatewise in
\eqref{eq:orbits} and using Yoneda in $\ho(\Cat)$ gives the
assertion for all $S$ and all injections.
\end{proof}

For $r=2$ the ordinary diagram already determines the coherent
one, since only the pair has nonzero data. Theorem A then
gives the square-zero quotient. For $r=1$ the only value is $K$.
In particular, the algebras in Example~\ref{ex:three} have
isomorphic ordinary diagrams at every depth.

\subsection{Explicit comparison maps for two-stage algebras}
The next computation exhibits the surviving quadratic term.
It also gives coordinates at each vertex without using
Theorem~\ref{th:ordinary}.

\begin{proposition}\label{prop:ordinary}
For every list in \eqref{eq:two} and every nonempty finite
label set $S$, the vertex on $S$ is equivalent to a free
graded-commutative algebra with zero differential on
\begin{equation}\label{eq:generators}
           (V\oplus Y)[1]\otimes_K\HF_0(S;K),
     \qquad \HF_0(S;K)=\ker(K^S\xrightarrow{\sum}K).
\end{equation}
If $F_i-G_i\in\J^3$ for all $i$, the diagrams of these
vertices in $\ho(\Cat)$ are isomorphic, simultaneously for
all finite nonempty sets and injections.
\end{proposition}
\begin{proof}
Choose an ordered monomial basis in $P$. For label $i$
and a word $w=v_1\cdots v_\ell$ of positive length, put
\[
       h_i(w)=(s_i v_1)v_2\cdots v_\ell,\qquad
       |s_i v|=|v|+1.
\]
Use this formula linearly on the chosen basis. A semifree
resolution of $K$ over $Q_F$ adjoins $s_iV,s_iY$ with
\begin{equation}\label{eq:contract}
        \dd s_i v=v,\qquad
        \dd s_i y=y-h_i(\dd y).
\end{equation}
Here $\dd h_i(w)=w$. Replacing $y$ by $y-h_i(\dd y)$
exhibits a tensor product of pairs $\dd u=w$, $\dd w=0$.
The degree-one derivation taking $w$ to $u$ and $u$ to zero
has commutator with $\dd$ equal to the word-length operator.
Dividing by length contracts the positive words over $K$. Use one copy per label in \eqref{eq:strict}.

Choose a root $o\in S$. Replacing just its resolution by $K$
is a quasi-isomorphism, since the other factors are semifree
over $Q_F$. This kills $V,Y,s_o V,s_oY$.
All remaining differentials vanish because the relations have
length at least two. The surviving copies of $s_iV,s_iY$
correspond to the basis $e_i-e_o$ of $\HF_0(S;K)$.

To compute a change of root, take cycle representatives before
the replacement. For $v$ use $s_i v-s_o v$. For $y$ use
\begin{align}
  b_{io}(y)&=s_i y-s_o y+k_{io}(\dd y),\label{eq:cycle}\\
  k_{io}(v_1\cdots v_\ell)
   &=(-1)^{|v_1|+1}(s_i v_1-s_o v_1)(s_o v_2)v_3\cdots v_\ell .
   \notag
\end{align}
The differential of $k_{io}(w)$ is $h_i(w)-h_o(w)$, so
\eqref{eq:cycle} is closed and projects to $s_i y$ at root $o$.

For any injection, relabel these representatives and then
project at the chosen target root. Terms of length at least
three in $k_{io}$ contain an unsuspended generator and vanish.
Only the quadratic part of $\dd y$ can affect the resulting
formula. The formulas thus coincide for $F$ and $G$ in the
asserted range. Choosing roots once identifies the diagrams
in $\ho(\Cat)$, since maps between the free zero-differential
models are determined up to homotopy by the homology images
of their generators.
\end{proof}

\begin{example}[A quadratic term survives]\label{ex:quadratic}
In the opening example take $d=2$ and use root $3$ on the
three-label vertex. Write $a_i=s_i x$, $b_i=s_i y$ for $i=1,2$
after replacing this root by $K$. In degree six the three
two-label generators for pairs $13,23,12$ have images
\[
                   b_1,\qquad b_2,\qquad b_1-b_2-a_1a_2 .
\]
For zero differential the last image is $b_1-b_2$.
The spans have dimensions three and two. Thus the homology
diagram itself distinguishes this pair.
\end{example}

For $d\ge3$ the opening pair has isomorphic diagrams in
$\ho(\Cat)$ by Proposition~\ref{prop:ordinary}, yet its
coherent diagrams differ for all $r\ge d+1$ by
Corollary~\ref{cor:hom}. In particular, agreement in the
ordinary homotopy category at every vertex and arrow does
not supply an equivalence of coherent diagrams.

\section{Polynomial observations on a common affine space}
\label{sec:geom}

We now realize the distinction of Corollary~\ref{cor:hom}
by explicit observation maps. The same source and simplicial
complex work for all lists with fixed $c,d$ and generator
multiplicities. The construction allows odd $c$.

\subsection{Adding full observations}

Let $B$ be a polynomial $K$-algebra and give each vertex of
a nonempty finite simplicial complex $\Delta$ a list of
polynomial functions on $\Spec B$. A face $J$ tests the
functions at its vertices jointly. Its ring $B_J\subseteq B$
is the subalgebra they generate, equivalently the coordinate
ring of the scheme-theoretic image. Use nonempty faces ordered by
inclusion and write
\[
             D_\Delta=\hocolim_J B_J \longrightarrow B .
\]
This colimit is taken in connective commutative $K$-algebras.
In particular the structure of an algebra under $B$ is imposed
only after choosing a full vertex. The maximum face cardinality
is the \emph{test size}.
The ordinary closure is exact when $H_0(D_\Delta)\to B$ is
an isomorphism. A vertex observing all coordinates gives a
section $B\to D_\Delta$. With that section fixed and a
point $p:B\to K$, the pointed fiber is the augmented algebra
$A=D_\Delta\tens_B K$.

For a finite set $S$ add a full observation at each label
and allow at most one new label in a face. The new complex is
the join of $\Delta$ with the discrete complex on $S$.
Denote the new algebra by $D_S$.

\begin{lemma}\label{lem:join}
For nonempty $S$ the pointed fibers $D_S\tens_B K$ form the
diagram $\UU_r(A)$ on $S\subseteq[r]$. Every such design
has test size exactly one larger than $\Delta$. Exact ordinary
closure is preserved.
\end{lemma}
\begin{proof}
For one new vertex the faces containing it are final in the
cone face poset, since adjoining the vertex is left adjoint
to their inclusion. Their diagram is constant at $B$ with a
contractible index category. The cone therefore computes $B$
under $D_\Delta$. For several vertices each chain of faces
is contained in a single cone, with the old face poset as
common intersection. Gluing the nerves along this intersection
identifies $D_S$ with the coproduct of $|S|$ copies of $B$
under $D_\Delta$, naturally in the labels. Taking $H_0$
computes the ordinary coproduct of the degree-zero rings.
Fix the original full vertex for every $S$.
The augmentations of the individual cones to $B$ are
equivalences under $D_\Delta$. All maps thus respect the
fixed section from $B$, and the coproduct under $D_\Delta$
is unchanged when computed in $B$-algebras.
Base change along $B\to K$ preserves it and gives
\eqref{eq:cube}. The face description gives the test size.
\end{proof}

For example, take every observation on $\Spec K[t]$ to be
$t$ and let $\Delta$ triangulate a wedge of $r$ spheres of
dimension $c$. The pointed fiber is free on $r$ generators in
degree $c$, by the free algebra calculation below. A single
sphere of dimension $rc$ similarly realizes the source in the
sharpness example for Theorem C. This realizes the two objects,
without requiring the two maps to come from maps of designs.

\subsection{A formula for attaching cones}

For a connected finite complex $L$ let $B[L]$ denote the
homotopy colimit of the constant algebra $B$ over its nonempty
face poset, or equivalently the tensor of $B$ by $|L|$.
Give every base vertex the full observation $B$. Attach
several cones, each on a connected subcomplex $L_\alpha$ of
$L$. There are no faces containing two apices.
Suppose the observation at apex $\alpha$ has polynomial image
ring $P_\alpha\subseteq B$. Choose a common base vertex in
all links and evaluate at the origin of $\Spec B$.

\begin{lemma}\label{lem:attach}
Write $B=K[t_1,\ldots,t_n]$. The pointed fiber has a semifree
model with the following generators, linear in the indicated
homology arguments.
\begin{enumerate}
\item There are closed generators $t_j[e]$ of degree $|e|$
for $e\in\HF_*(L;K)$.
\item For each polynomial coordinate $s$ of $P_\alpha$
there is a generator $\theta_s[e]$ of degree $|e|+1$ for
$e\in\HF_*(L_\alpha;K)$. Its differential is computed by
substitution in the polynomial $s(t)$. A monomial
$t_{j_1}\cdots t_{j_l}$ of positive length contributes
\begin{equation}\label{eq:diag}
      \sum t_{j_1}[e_1]\cdots t_{j_l}[e_l],
        \qquad
      \sum e_1\otimes\cdots\otimes e_l
                =\overline\delta_l(\iota_{\alpha *}e),
\end{equation}
where $\iota_\alpha:L_\alpha\to L$ is inclusion and
$\overline\delta_l$ is the $l$-fold homology diagonal
projected onto positive degrees in every factor. Constants
contribute zero.
\end{enumerate}
\end{lemma}
\begin{proof}
For one cone restrict to the final subposet of faces
containing its apex. At its initial object the value is
$P_\alpha$, and the rest is the constant diagram $B$ over
the nonempty faces of $L_\alpha$. A cocone amounts to a
map from $B[L_\alpha]$ and a map from $P_\alpha$ agreeing
coherently on $P_\alpha[L_\alpha]$. The map from the base is the pushout leg from
$B[L_\alpha]$, by the natural transformation adjoining the
apex to a base face. The chosen section factors through $B[L]$. Gluing the cones to $L$
now gives the following pointed fiber, where the tensor
products indexed by $\alpha$ are over $K$.
\begin{equation}\label{eq:pushgeometry}
  (B[L]\tens_B K)
      \ \cop_{\bigotimes_\alpha P_\alpha[L_\alpha]}\
                  \bigotimes_\alpha P_\alpha .
\end{equation}
Indeed each chain involving a new apex belongs to its own
cone, so the gluings use only the specified base subcomplexes.
The right arrow from the common algebra collapses each link.
We may center the polynomial generators by replacing $s$ with
$s-s(0)$. The degree-zero generator then maps to zero on the
left and to this centered coordinate on the right.

For a vector space $W$ in degree zero, freeness gives
\[
       (\sa W)[L]\simeq\Sym_K(W\otimes C_*(|L|;K)).
\]
Split the chains onto homology over $K$, representing the
degree-zero class by the base vertex. This identifies
$B[L]\tens_B K$ with the free algebra on the positive copies
of the variables. Before evaluation at the origin, substitution
of a monomial at one point of the space uses the same point
in all its factors. On the generator complex this is the
diagonal into $C_*(|L|^l;K)$, followed by the Künneth
equivalence and multiplication of the labelled factors.
Passing to homology and setting the degree-zero variables
to zero gives \eqref{eq:diag} with the graded signs.

The common source of the two arrows in \eqref{eq:pushgeometry}
is free up to equivalence. Thus their homotopy classes are
determined by the homology images of the generators.
Choosing representatives separately suffices for a span,
which has no composable nonidentity arrows. No natural
splitting of all chain coalgebras is needed.
Resolve the right collapse by adjoining $\theta_s[e]$ with
differential $s[e]$ for every positive class. Each pair
contracts by the word-length argument in Proposition~\ref{prop:ordinary}. Pushing out gives
the asserted model.
\end{proof}

\Needspace{15\baselineskip}
\subsection{A design for all coefficient lists}

\begin{theorem}\label{th:design}
Fix $b,a,c\ge1$ and $d\ge2$. For every list of $a$ elements
of $\Sym_K^d(V)$ on $b$ generators in degree $c$, a common
design on $\A_K^{bd+a}$ of test size $dc+2$ has pointed fiber
\begin{equation}\label{eq:stabilized}
                    Q_F\otimes_K E ,
\end{equation}
where $E$ is free with zero differential on generators of
degrees strictly greater than $c$, independent of $F$.
Only one observation varies with $F$. All tested images are
affine spaces, all tested inclusions and their maps to $B$
are polynomial extensions, and ordinary closure is exact.

After the enlargement of Lemma~\ref{lem:join}, the test size
is $dc+3$ for all nonempty entries. The resulting unmarked
coherent cubes have the orbit classification of Corollary~\ref{cor:hom}.
Whenever a nonzero list exists, it first differs from zero
at depth $d+1$. For $d\ge3$ the diagrams in the
ordinary homotopy category agree at every depth.
\end{theorem}
\begin{proof}
Let $L=(S^c)^d$ with coordinate spheres $L_q$ through the
basepoint and full diagonal $L_\delta\cong S^c$.
Use the ordered product triangulation of $d$ copies of the
boundary of a $(c+1)$-simplex with a fixed vertex. The
coordinate spheres and the diagonal are subcomplexes.
Let $e_I$ be the product homology class for the nonempty
set of factors $I\subseteq[d]$, oriented in increasing order.
Write $e_q$ for $e_{\{q\}}$. The diagonal sphere represents
$\sum_q e_q$ in degree $c$.

Take the coordinate ring
\[
       B=K[t_{j,q},u_i:1\le j\le b,\ 1\le q\le d,\ 1\le i\le a].
\]
Fix an ordered basis $X_1,\ldots,X_b$ of $V$. In the ordered
monomial expression for $F_i$, replace
$X_{j_1}\cdots X_{j_d}$ by $t_{j_1,1}\cdots t_{j_d,d}$
to obtain an ordinary polynomial $\widetilde F_i$.
Observe all coordinates at every base vertex.
For each row below add a separate apex on the indicated link,
with one apex per $q$ in the third row.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Link & Observed functions at the apex\\
\midrule
$L$ & $u_i+\widetilde F_i$ for $1\le i\le a$\\
$L$ & $u_i$ for $1\le i\le a$\\
$L_q$, $1\le q\le d$ & $t_{j,k}$ for all $j$ and $k\ne q$\\
$L_\delta$ & $t_{j,q}-t_{j,1}$ for all $j$ and $2\le q\le d$\\
\bottomrule
\end{tabular}
\end{center}
Each list extends to polynomial coordinates on the source,
by translation or linear change of variables. All faces except
apex singletons observe $B$. The base is connected and
every apex is attached to it. Thus the ordinary colimit is
$B$ and all the claimed extension properties hold. The cones
on $L$ have dimension $dc+1$.

Apply Lemma~\ref{lem:attach}. Subtract the generators for
the second row from those for the first, leaving generators
$y_{i,I}$ of degrees $c|I|+1$. Cancel the second-row pairs
with $u_i[e_I]$. Denote the remaining base generators by
$x_{j,k;I}=t_{j,k}[e_I]$. The third row kills all
$x_{j,k;\{q\}}$ with $k\ne q$. Modulo these variables the
last row kills the independent differences
\[
            x_{j,q;\{q\}}-x_{j,1;\{1\}}\quad(q>1).
\]
Call the common survivor $X_j$. These cancellations are
valid in the presence of the other differentials. If
$\dd\theta=x$ is one of the linear pairs, a term $xh$
with $h$ a polynomial in closed variables can be removed
from any remaining differential by subtracting $\theta h$
from its generator. A linear basis change and these
subtractions split off the contractible pairs.

Only $e_{[d]}$ can contribute to a reduced $d$-fold diagonal,
by degree. Its terms assign the $d$ primitive sphere classes
bijectively to the $d$ output slots, with the signs of the
graded permutations, namely $(\operatorname{sgn}\sigma)^c$. In the polynomial lift the $q$th slot
uses $t_{j_q,q}$. All assignments except the identity contain
a variable just killed by the third row. The identity has
sign $+1$ and gives the prescribed ordered product, also for
odd $c$. Even repeated indices $j_q$ use distinct slots $q$,
so no factorial occurs. We obtain
\[
           \dd y_{i,[d]}=F_i(X),\qquad
           \dd y_{i,I}=0\quad(0<|I|<d).
\]
The free factor $E$ consists of these last closed $y_{i,I}$
and the $x_{j,k;I}$ with $|I|\ge2$. This proves
\eqref{eq:stabilized}.

For $r\le d$ apply Lemma~\ref{lem:change} with the generators
of $E$ included among the closed generators. For $r>d$,
Proposition~\ref{prop:error} recovers homology with products
through degree $dc$, since $rc>dc$. Degree $c$ is exactly
$V$. In degree $dc$ the kernel of multiplication from
$\Sym_K^d(V)$ is precisely the span of the $F_i$, since the
first nonzero boundaries can only come from the $y_{i,[d]}$.
An equivalence must therefore preserve its orbit. Conversely
a change on $V$ and a constant change among the top $y$'s
give an isomorphism whenever the spans are in the same orbit.
Extend by the identity on $E$. The final assertion follows
from Proposition~\ref{prop:ordinary}.
\end{proof}

Thus the number of labels can grow at fixed test size.
No optimality of the source dimension or the number of vertices
is asserted.

\Needspace{32\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.


\end{document}